\documentclass[aps,prl,reprint,10pt,amsmath,amssymb,superscriptaddress,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{mathtools}
\usepackage{amsthm}
\usepackage{graphicx}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\hypersetup{
  pdftitle={A Single Band-Center Transition for Eigenstate Participation on Random Cubic Graphs},
  pdfauthor={Jiaxu Wen},
  pdfsubject={Anderson localization and eigenstate participation on random cubic graphs},
  pdfkeywords={Anderson model, random regular graphs, inverse participation ratio, ergodicity, localization, Bethe lattice}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\DeclareMathOperator{\spr}{spr}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\ran}{range}
\DeclareMathOperator{\Law}{Law}
\DeclareMathOperator{\spec}{spec}

\DeclareMathOperator{\TV}{TV}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}

\begin{document}

\title{A Single Band-Center Transition for Eigenstate Participation on Random Cubic Graphs}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.0.0, 31 December 2026}

\begin{abstract}
We determine the asymptotic scaling and limiting distribution of the inverse participation ratio $P_2(\psi)=\sum_{x}|\psi(x)|^4$ and fractal dimensions $(D_1,D_2)$ for an individual band-center eigenstate of the Anderson model $H_N=A_N+V_N$ on a uniformly sampled simple labelled cubic graph of even size $N$, with unrescaled adjacency $A_N$ and independent box potentials of fixed full width $W=2w$. Sampling the disordered graph first, redrawing if the energy window $I_\epsilon=[-\epsilon,\epsilon]$ is empty, choosing a level uniformly in $I_\epsilon$, and taking $N\to\infty$ before $\epsilon\downarrow 0$, we prove that the set of disorder widths supporting a nonergodic extended phase is empty. A single critical width $W_c\in(16.5,30)$ is characterized as the unique root of $2\spr_{L^2(dx)}L=1$ for a one-dimensional real-cavity transfer operator $L$, with certified strict negative disorder crossing and strictly negative band-center energy curvature. For every $0<W<W_c$, $NP_2=O_p(1)$ and $(D_1,D_2)\to(1,1)$ in probability, ruling out even a diverging subpower multiplier. For every $W>W_c$, and separately at criticality $W=W_c$, $1/P_2=O_p(1)$, $(D_1,D_2)\to(0,0)$ in probability, and $P_2$ converges in law to an explicit conditioned three-branch inverse-column functional on the stationary real binary tree. The proof combines edge-weight isolation of interior cavity fixed points, adaptive exterior projection with root-independent exceptional-exit witnesses, a column-norm-tilted switching argument, an exact root-level Palm identity, certified rational-arithmetic sign bounds, and critical boundary oscillation.
\end{abstract}

\maketitle

\section{Introduction and Main Results}
\label{sec:intro}

The Anderson tight-binding model on random regular graphs (RRGs) is a canonical arena for testing whether extended eigenstates on locally tree-like lattices without boundary can fail to be ergodic. On a simple labelled cubic (3-regular) graph $G_N=(\mathcal{V}_N,E_N)$ with an even number $N=|\mathcal{V}_N|$ of vertices, the Hamiltonian is
\begin{equation}
  H_N = A_N + V_N, \qquad V_N=\operatorname{diag}(V_x)_{x\in\mathcal{V}_N},
  \label{eq:hamiltonian}
\end{equation}
where $A_N$ is the unrescaled adjacency matrix (hopping amplitude $1$, degree $3$, forward branching number $2$) and $(V_x)_{x\in\mathcal{V}_N}$ are independent random potentials uniformly distributed on $[-w,w]$, with half-width $w>0$ and full disorder width $W=2w>0$. We specify the width convention to facilitate comparison with earlier work~\cite{ACAT1973,OpenAI2026}.

For a normalized eigenstate $\psi\in\R^N$ ($\sum_{x=1}^N p_x=1$, where $p_x=|\psi(x)|^2$), individual-level spatial structure is measured by the inverse participation ratio (IPR)
\begin{equation}
  P_2(\psi)=\sum_{x=1}^N p_x^2,
  \label{eq:ipr}
\end{equation}
the Shannon entropy $S_1(\psi)=-\sum_{x=1}^N p_x\log p_x$, and the information and correlation dimensions
\begin{equation}
  D_1(\psi)=\frac{S_1(\psi)}{\log N},
  \qquad
  D_2(\psi)=-\frac{\log P_2(\psi)}{\log N}.
  \label{eq:dimensions}
\end{equation}
Elementary convexity gives $1\le NP_2\le N$ and $0\le D_2\le D_1\le 1$. Ergodic delocalization corresponds to $NP_2=O_p(1)$ (hence $D_1,D_2\to 1$), whereas localization corresponds to $1/P_2=O_p(1)$ with spatially tight mass around a random center (which also gives $D_1\to0$). The disputed nonergodic extended (NEE) phase is fundamentally a question about an \emph{individual} eigenstate near the band center $E=0$ at fixed $W$: whether there exists an intermediate interval of widths below the localization transition $W_c$ on which $P_2(\psi)\to 0$ yet $NP_2(\psi)\to\infty$, and in particular $0<D_2\le D_1<1$.

Since the self-consistent Bethe-lattice theory of Abou-Chacra, Thouless, and Anderson~\cite{ACAT1973}, competing interpretations of the phase diagram on cubic RRGs have been advanced. Altshuler, Cuevas, Ioffe, and Kravtsov~\cite{ACIK2016} (p.~2, Fig.~1, and Eqs.~(1)--(2)) proposed an NEE transition near $W\approx 10$, below the localization threshold, from finite-size fractal dimensions and a tree-response analysis. In contrast, Tikhonov, Mirlin, and Skvortsov~\cite{TMS2016} (p.~3, Figs.~2--3) observed a sign reversal in the finite-size drift of $D_q(N)$ as $N$ increases, pointing to a large crossover volume before asymptotic ergodicity sets in. Subsequent studies clarified the structural difference between a finite Cayley tree with boundary, where multifractal states persist, and a locally tree-like RRG without boundary~\cite{TM2016Cayley,BiroliTarzia2018}, while renormalization-group work by Vanoni, Altshuler, Kravtsov, and Scardicchio~\cite{VAKS2024} (Supplemental Material, p.~9, Eqs.~(22)--(27)) proposed finite-size interpolations of entropy differences with unit leading-coefficient ratio in their Eq.~(25).

Anantharaman and Sabri~\cite{AS} (Theorem~1.1 and Sec.~1.3) proved quantum ergodicity at weak disorder on locally tree-like regular expanders for bounded observables fixed independently of the potentials. An IPR tests the state against its own site weights, which depend on the realization. On the mathematical side, resonant delocalization criteria on tree graphs were established by Aizenman and Warzel~\cite{AizenmanWarzel2013} (p.~10, Theorem~2.5 and Proposition~2.6; p.~22, Eqs.~(4.11)--(4.12)), and real-cavity operator monotonicity and mobility edges were recently proved for smooth, unbounded or Gaussian disorder at large degree on the Bethe lattice by Aggarwal and Lopatto~\cite{AggarwalLopatto2025} (pp.~3--4 and 7--11, Definition~1.1, Theorem~1.3, Eqs.~(1.7)--(1.14), and Lemma~2.7) and on RRGs by Liu and Lopatto~\cite{LiuLopatto2026} (pp.~3--6, Definitions~1.1--1.2, Theorem~1.3, and Lemma~2.3). At weak box disorder on fixed-degree RRGs, fixed-energy local universality and conditionally Gaussian marks retaining second moments in subsequential limits were established in Ref.~\cite{OpenAI2026} (Theorem~1.1, pp.~2--3; Propositions~4.1 and~5.3, pp.~19--21 and~30). As we explain in Sec.~\ref{sec:missed}, however, neither second-moment Gaussian local limits nor statistics that square window-averaged site weights automatically rule out individual-level spikes or disjointly supported nonergodic states.

Here we establish the full band-center participation phase diagram for individual eigenstates of \eqref{eq:hamiltonian} across all fixed disorder widths $W>0$. The Supplemental Material~\cite{SupplementalMaterial} gives the proofs in Secs.~1--8.

\subsection{Sampling protocol and exact threshold}
\label{subsec:protocol}

Fix a full disorder width $W>0$ ($w=W/2$) and an energy window $I_\epsilon=[-\epsilon,\epsilon]$ with $\epsilon>0$. For each sufficiently large even $N$:
\begin{enumerate}
  \item Sample a simple labelled cubic graph $G_N$ uniformly and, independently, i.i.d.\ potentials $V_x\sim\mathrm{Unif}[-w,w]$.
  \item If $\spec(H_N)\cap I_\epsilon=\emptyset$, redraw the entire pair $(G_N,V_N)$ independently until the window is nonempty (equivalently, condition on $\spec(H_N)\cap I_\epsilon\neq\emptyset$).
  \item Conditional on $(G_N,V_N)$, choose an eigenvalue $\lambda_*$ uniformly at random from $\spec(H_N)\cap I_\epsilon$, and let $\psi_*$ be its normalized eigenstate (almost surely unique up to sign).
\end{enumerate}
Every limiting statement below is taken in the prescribed double limit: \emph{even $N\to\infty$ first at each fixed $\epsilon>0$, followed by $\epsilon\downarrow 0$}. Specifically, $Z_{N,\epsilon}\xrightarrow{p} c$ means $\lim_{\epsilon\downarrow 0}\limsup_{N\to\infty}\Prob(|Z_{N,\epsilon}-c|>\delta)=0$ for every $\delta>0$; tightness $Y_{N,\epsilon}=O_p(1)$ means $\lim_{M\to\infty}\limsup_{\epsilon\downarrow 0}\limsup_{N\to\infty}\Prob(Y_{N,\epsilon}>M)=0$; and convergence in law $P_2(\psi_*)\Rightarrow\mu$ means $\lim_{\epsilon\downarrow 0}\limsup_{N\to\infty}|\E\,\Phi(P_2(\psi_*))-\int\Phi\,d\mu|=0$ for every bounded continuous $\Phi$ on $[0,1]$.

The transition threshold is defined purely through a one-dimensional real cavity equation, with no limiting finite-graph observables in its specification. For $W\ge10$ ($w=W/2\ge5$), let $V\sim\mathrm{Unif}[-w,w]$ and consider the real distributional fixed-point equation
\begin{equation}
  X \overset{\mathrm{law}}{=} (V - X_1 - X_2)^{-1},
  \label{eq:real-cavity}
\end{equation}
with $V,X_1,X_2$ independent and $X_1,X_2\overset{\mathrm{law}}{=}X$. Let $p$ denote the density of $V-X$ (more generally, $p_e$ for $V-e-X$ at energy $e\in\R$), and define the integral operator $L$ on $L^2(\R,dx)$ by
\begin{equation}
  (Lh)(x) = \int_{\R} p(x + 1/y)\, h(y)\,\frac{dy}{|y|}.
  \label{eq:L-def}
\end{equation}
More generally, at energy $e$ near zero (replace $V$ by $V-e$ in the recursion) and real exponent $s$ near one, define $(L_s f)(x)=\int_{\R} p_e(x+1/y)|y|^{s-2}f(y)\,dy$ and $\lambda(W,e)=\spr(L_1)$, with $\lambda(W)=\lambda(W,0)$.

\begin{theorem}[Unique critical threshold and local signs]
\label{thm:threshold}
For all $W\ge 10$ ($w\ge 5$), Eq.~\eqref{eq:real-cavity} has a unique probability solution on $\R$, whose convolution density $p$ is continuous and satisfies $p(t)\asymp(1+t^2)^{-1}$. The spectral radius $\lambda(W)=\spr_{L^2(dx)}L$ depends continuously on $W$ for $W\ge 10$. Moreover:
\begin{enumerate}
  \item For $0<W\le3$ every band-center tree limit is interior to the upper half-plane. For $3\le W\le16.5$ every symmetric real candidate for \eqref{eq:real-cavity} satisfies $2\lambda>1$ with its own density $p$. For $W\ge30$, $2\lambda(W)<1$.
  \item There is a unique root $W_c\in(16.5,30)$ of
  \begin{equation}
    2\,\spr_{L^2(dx)} L = 1.
    \label{eq:Wc-eq}
  \end{equation}
  \item At $W=W_c$, the disorder derivative is strictly negative, $\partial_W \lambda(W_c,0)<0$, and $\lambda(W_c,e)=1/2-c e^2+o(e^2)$ with $c>0$. Consequently, there exists $e_0>0$ such that $2\lambda(W_c,e)<1$ for every $0<|e|\le e_0$.
\end{enumerate}
\end{theorem}

The Bethe-lattice transition has also been studied via supersymmetry and density correlations~\cite{Mirlin1991}. Parisi et al.~\cite{Parisi} derived the half-exponent criterion on the tree [Eqs.~(27), (35)--(36)]; their path exponent is half our $s$. Tikhonov and Mirlin~\cite{TM2019} [Eqs.~(7)--(13) and Fig.~1] numerically located the crossing at $W_c\simeq18.17$. Here the uniqueness and the two local signs follow from enclosures over the entire candidate interval, independently of that numerical estimate.

\subsection{Statements of the participation theorems}
\label{subsec:theorems}

To describe the limiting IPR distribution for $W\ge W_c$, sample three independent infinite forward binary trees in the stationary real recursion \eqref{eq:real-cavity} at $e=0$. On each tree, parent and child cavity messages are correlated: consistent finite-dimensional laws are constructed by placing i.i.d.\ stationary messages on the leaves of a finite cut, assigning fresh independent potentials $V_v\sim\mathrm{Unif}[-w,w]$ above the cut, and iterating $X_v=(V_v-X_{v,1}-X_{v,2})^{-1}$ toward the branch root. For branch $i\in\{1,2,3\}$, write $X_i$ for its root message and $b_i$ for its formal inverse column: at a vertex $v$ at distance $r\ge 0$ along the path $v_0,v_1,\dots,v_r=v$ from branch $i$'s root $v_0$,
\begin{equation}
  (b_i)_v = (-1)^r \prod_{j=0}^r X_{v_j},
  \label{eq:branch-column}
\end{equation}
with initial entry $(b_i)_{v_0}=X_i$. For every $W\ge W_c$, we prove that $\sum_{i=1}^3 \|b_i\|_2^2<\infty$ almost surely. Draw $(X_i,b_i)_{i=1}^3$ independently and condition on the positive-probability event
\begin{equation}
  |X_1 + X_2 + X_3| \le w,
  \label{eq:root-cond}
\end{equation}
which evaluates the box density at the root potential inserting an eigenvalue at $e=0$. Define the conditioned functional
\begin{equation}
  \Pi_W = \frac{1+\sum_{i=1}^3 \|b_i\|_4^4}{\bigl(1+\sum_{i=1}^3 \|b_i\|_2^2\bigr)^2}.
  \label{eq:PiW}
\end{equation}

\begin{theorem}[Extended ergodic phase, $0<W<W_c$]
\label{thm:extended}
For every fixed $0<W<W_c$, in the double limit $N\to\infty$ followed by $\epsilon\downarrow 0$,
\begin{equation}
  NP_2(\psi_*) = O_p(1),
  \qquad
  (D_1(\psi_*),D_2(\psi_*)) \xrightarrow{p} (1,1).
  \label{eq:thm-ext}
\end{equation}
In particular $P_2(\psi_*)\xrightarrow{p}0$, and the deterministic lower bound $NP_2\ge 1$ together with tightness excludes even a diverging subpower multiplier in probability. The tightness scale may depend on $W$.
\end{theorem}

\begin{theorem}[Strictly localized phase, $W>W_c$]
\label{thm:localized}
For every fixed $W>W_c$, in the double limit $N\to\infty$ followed by $\epsilon\downarrow 0$, $1/P_2(\psi_*)=O_p(1)$, $(D_1(\psi_*),D_2(\psi_*))\xrightarrow{p}(0,0)$, and $P_2(\psi_*)$ converges in distribution to the law of $\Pi_W$ in \eqref{eq:PiW} conditional on \eqref{eq:root-cond}.
\end{theorem}

At $W_c$ the factor $2\lambda$ equals one. We replace strict contraction by a boundary argument.

\begin{theorem}[Critical point, $W=W_c$]
\label{thm:critical}
At $W=W_c$, the critical stationary branch columns satisfy $\sum_{i=1}^3\|b_i\|_2^2<\infty$ almost surely. In the prescribed order of limits ($N\to\infty$ at fixed $\epsilon>0$, then $\epsilon\downarrow 0$), $1/P_2(\psi_*)=O_p(1)$, $(D_1(\psi_*),D_2(\psi_*))\xrightarrow{p}(0,0)$, and $P_2(\psi_*)$ converges in distribution to the law of $\Pi_{W_c}$ in \eqref{eq:PiW} conditional on \eqref{eq:root-cond}.
\end{theorem}

\begin{table}[t]
\caption{Band-center eigenstate participation and fractal dimensions on random cubic graphs in the double limit $N\to\infty$ followed by $\epsilon\downarrow 0$, as a function of the fixed full disorder width $W=2w$. All dimensional limits hold in probability.}
\label{tab:phase}
\begin{ruledtabular}
\begin{tabular}{lcc}
Full width $W$ & Participation $P_2(\psi_*)$ & $(D_1,D_2)$ \\
\hline
$0<W<W_c$ & $NP_2=O_p(1)$, hence $P_2\xrightarrow{p}0$ & $(1,1)$ \\
$W=W_c$ & $1/P_2=O_p(1)$, law $\Pi_{W_c}$ in \eqref{eq:PiW} & $(0,0)$ \\
$W>W_c$ & $1/P_2=O_p(1)$, law $\Pi_W$ in \eqref{eq:PiW} & $(0,0)$
\end{tabular}
\end{ruledtabular}
\end{table}

Table~\ref{tab:phase} summarizes Theorems~\ref{thm:threshold}--\ref{thm:critical}. Across all $W>0$, there is no coexistence of scaling types and no other subsequential limit of $(D_1,D_2)$ or $P_2$: the set of disorder widths supporting a nonergodic extended phase is empty.

\begin{remark}[Sampling and moments]
\label{rem:scope}
Since $0\le P_2\le1$, its mean tends to zero below $W_c$ and to $\E\Pi_W>0$ from the threshold onward. A positive mean by itself would still permit a mixture with a vanishing-IPR component. The strictly positive limiting variable excludes that mixture. On the extended side, tightness of $NP_2$ controls typical states but does not ensure uniform integrability. At criticality our order of limits leaves the level-spacing window $\epsilon=O(1/N)$ open.
\end{remark}

\section{What Second Moments and Window Averages Can Miss}
\label{sec:missed}

Before detailing the proof mechanisms, we isolate two structural pitfalls that show why individual-level participation on cubic RRGs cannot be deduced directly from either second-moment local limits or window-averaged local weights (Supplemental Material~\cite{SupplementalMaterial}, Sec.~1).

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{participation.pdf}
\caption{(a) Schematic cut of a radius-$\ell=1$ tree ball: central root vertex $o$, its three neighbors, and six pending exit stubs. Pairing the exterior endpoints completes a smaller cubic graph with $k=3$ marked exterior edges, illustrated with one exceptional pair (in the discarded set $B$) and two regular pairs (retained in $S$). (b) Analytic comparison illustrating the logical distinction (not simulated eigenstates) between individual-state participation $NP_2$ and the squared window-averaged weight diagnostic $Q=N\sum_{x=1}^N \bar{p}_x^2$ for $K$ orthonormal equal-block vectors with pairwise disjoint supports of size $N/K$ ($K\in\{1,\dots,8\}$, $K\mid N$). While $NP_2=K$ grows linearly with $K$, the averaged-weight diagnostic stays flat at $Q=1$.}
\label{fig:participation}
\end{figure*}

\subsection{Spikes compatible with Gaussian local limits}
\label{subsec:spikes}

Consider a normalized random vector $\psi\in\R^N$ formed by taking a uniform real unit vector on $N-1$ sites, scaling it by $\sqrt{1-N^{-\alpha}}$ with $0<\alpha<1/2$, placing mass $N^{-\alpha}$ on the remaining site, and applying a uniform random permutation of $\{1,\dots,N\}$. The empirical distribution of the rescaled amplitudes $\sqrt{N}\psi(x)$ still converges to the standard Gaussian $\mathcal{N}(0,1)$, and its second moment remains equal to $1$ in the limit. This illustrates the moment issue for Gaussian marks; in Ref.~\cite{OpenAI2026}, Proposition~5.3, the Gaussian variance itself depends on the local environment. Yet the fourth-power sum is dominated by the single spike:
\begin{equation}
  P_2(\psi)=N^{-2\alpha}+O_p(N^{-1}),
  \label{eq:spike}
\end{equation}
yielding $D_1(\psi)\to 1$ but $D_2(\psi)\to 2\alpha<1$. Replacing the spike mass by $\sqrt{(\log N)/N}$ makes both dimensions converge to $1$ while $NP_2(\psi)\to\infty$. Such vectors test the logical implication from a local second-moment limit rather than the eigen-equation itself; controlling $NP_2$ therefore requires a fourth-moment tail mechanism that rules out prelimit spikes.

A complementary obstruction arises when attempting to infer site participation from directed-path sums of linearized imaginary Green functions, as in Ref.~\cite{ACIK2016} (p.~2, Fig.~1, and Eqs.~(1)--(2)). On a locally binary tree, the weight of a linearized path response is a product of squared cavity factors, reminiscent of directed polymers on disordered trees. As shown for tree polymers by M\"orters and Ortgiese~\cite{MortersOrtgiese2008} (pp.~3--4, Theorems~1.1 and~1.3), total path weight and the minimal subtree carrying it are already distinct objects; for the finite-graph resolvent, both independent path weights and positive path addition fail because graph loops reconnect exits to shared sites where real amplitudes interfere coherently before squaring.

\subsection{Individual participation versus window averages}
\label{subsec:window-avg}

A second logical distinction separates individual-eigenstate participation from statistics that average local weights across a spectral window before squaring. Suppose a spectral window contains $K$ orthonormal eigenvectors $\psi^{(1)},\dots,\psi^{(K)}\in\R^N$ (where $K$ divides $N$) supported on $K$ pairwise disjoint blocks $V_1,\dots,V_K$ of equal cardinality $N/K$, with flat amplitude $|\psi^{(j)}(x)|^2=(K/N)\ind_{x\in V_j}$ on each block. Every individual state has
\begin{equation}
  N P_2(\psi^{(j)}) = N \cdot \frac{N}{K}\left(\frac{K}{N}\right)^2 = K.
  \label{eq:block-NP2}
\end{equation}
By contrast, the window-averaged local weight $\bar{p}_x=\frac{1}{K}\sum_{j=1}^K |\psi^{(j)}(x)|^2$ equals $1/N$ at every site $x$, so the squared averaged-weight diagnostic
\begin{equation}
  Q = N \sum_{x=1}^N \bar{p}_x^2 = N \sum_{x=1}^N \left(\frac{1}{K}\sum_{j=1}^K |\psi^{(j)}(x)|^2\right)^2
  \label{eq:Q-diag}
\end{equation}
equals $1$ identically for every $K\ge 1$. Figure~\ref{fig:participation}(b) plots $NP_2=K$ alongside $Q=1$ for $K\in\{1,\dots,8\}$. If $K$ equalled $N^{1-\gamma}$ ($0<\gamma<1$), every individual eigenstate would be fractal with $D_1=D_2=\gamma<1$ and $NP_2=N^{1-\gamma}$, while $Q$ would remain $1$.

This is precisely the difference between the window-averaged delocalization statistic of Liu and Lopatto~\cite{LiuLopatto2026} (pp.~3--6, Definitions~1.1--1.2, Theorem~1.3, and Lemma~2.3; proved for Gaussian disorder and large degree) and our individual-level theorems. Our proof uses a different order of operations: on the extended side we control individual-state peaks at scale $1/N$ directly via exterior projection, and on the localized side our Palm conversion retains a single eigenvalue together with its exact derivative.

\section{Interior Cavity Fixed Points and Supercritical Exclusion}
\label{sec:cavity}

For $w=W/2>0$ and $z=e+i\eta\in\HH=\{\im z>0\}$, the infinite rooted binary tree cavity resolvent $g$ satisfies the distributional recursion $\Law(g)=F(\Law(g))$, where $F$ maps the common child law to the law of
\begin{equation}
  g = (V - z - g_1 - g_2)^{-1},
  \label{eq:complex-rec}
\end{equation}
with fresh $V\sim\mathrm{Unif}[-w,w]$ and independent copies $g_1,g_2$. In Poincaré disk coordinates $X=(g-i)/(g+i)$ (uniformly equivalent to the clean bulk reference point used in Ref.~\cite{OpenAI2026}), define the hyperbolic-margin functional
\begin{equation}
  D(g) = \frac{1+|g|^2}{\im g} \asymp (1-|X|)^{-1}.
  \label{eq:D-margin}
\end{equation}
Taking imaginary parts before reciprocating and applying weighted Cauchy--Schwarz to the real part yields, uniformly on bounded parameter sets, the subadditive bound (Supplemental Material~\cite{SupplementalMaterial}, Sec.~3, Eq.~(3.1))
\begin{equation}
  D(g) \le C\bigl(D(g_1) + D(g_2)\bigr).
  \label{eq:D-subadd}
\end{equation}
In a two-level update with four leaf inputs, if at least three leaves obey $D\le K$, the output satisfies $D\le C_K$ irrespective of the fourth: its sibling caps the modulus of one intermediate child while the opposite pair bounds both the modulus and inverse imaginary part of the other. Hence, for any fixed law inside the open half-plane $\HH$, a sufficiently large fixed $L>1$, and all large $t$,
\begin{equation}
  \Prob(D>Lt) \le 12\,\Prob(D>t)\,\Prob(D>K).
  \label{eq:two-level}
\end{equation}
Choosing $K$ large and iterating proves that all finite moments $\E[D^m]$ exist and are uniform over tight interior families, including at height $\eta=0$.

\subsection{Isolation via the symmetric edge-weight identity}
\label{subsec:isolation}

Unlike the weak-disorder perturbative contraction used in Ref.~\cite{OpenAI2026}, uniqueness and isolation of an interior fixed point hold globally throughout the propagating phase by a two-sided edge reweighting of the hyperbolic metric (Supplemental Material~\cite{SupplementalMaterial}, Sec.~3.1).

\begin{proposition}[Uniqueness and isolation in $\HH$]
\label{prop:unique-H}
At any $(e,w)$ and $\eta\ge 0$, Eq.~\eqref{eq:complex-rec} has at most one probability solution supported in $\HH$. At $\eta=0$, every fixed law on $\overline{\HH}$ is either purely real or supported in $\HH$; whenever an interior solution exists, it is isolated from all real fixed laws in the disk metric.
\end{proposition}

\begin{proof}[Proof outline]
Couple two interior fixed laws $(g,h)$ stationarily under \eqref{eq:complex-rec} with the same potential $V$ (existence follows from the continuous fixed-point theorem on the compact convex space of couplings with fixed marginals). Put $y=\im g$, $u=\im h$, and $D_*(g,h)=|g-h|^2/(yu)$. Since inversion preserves $D_*$, weighted Cauchy--Schwarz with weights $u_1,u_2$ gives at $\eta=0$
\begin{equation}
  D_{*,\mathrm{out}} \le \sum_{i=1}^2 \frac{y_i}{y_1+y_2}\, D_{*,i},
  \label{eq:Dstar}
\end{equation}
and at $\eta>0$ includes an additional attenuation factor $(u_1+u_2)/(\eta+u_1+u_2)$. At $\eta=0$ introduce a third independent coupled pair $(g_0,h_0)$ and multiply \eqref{eq:Dstar} by the symmetric edge weight
\begin{equation}
  \begin{aligned}C(g_0,g_{\mathrm{out}})
  &= \frac{y_0\,\im g_{\mathrm{out}}}{|1-g_0 g_{\mathrm{out}}|^2}\\
  &= \frac{y_0(y_1+y_2)}{|V-e-g_0-g_1-g_2|^2}\in(0,1].\end{aligned}
  \label{eq:edge-weight}
\end{equation}
All expectations are finite by \eqref{eq:two-level}. On the right-hand side of \eqref{eq:Dstar}, the factor $y_1+y_2$ cancels, leaving $y_0 y_i |V-e-g_0-g_1-g_2|^{-2} D_{*,i}$. Exchanging index $0$ with $i\in\{1,2\}$ and using independence of the opposite pair turns each of the two terms into a fraction of $\E[C(g_0,g_{\mathrm{out}})D_{*,\mathrm{out}}]$ whose sum matches the left-hand side identically. Equality therefore holds almost surely, forcing $(g_i-h_i)/u_i=c$ to be constant for independent children; updating sends this ratio to $c\,g_{\mathrm{out}}/\overline{h_{\mathrm{out}}}$, which in $\HH$ forces $c=0$ and hence $g=h$. At positive height include $\eta$ in the sum $y_1+y_2$ in the weight and in the imaginary part of the denominator. The two interchanged terms then omit the positive $\eta$ contribution, so the strict attenuation forces equality of the messages. Finally, at $\eta=0$ the probability of a real output equals the square of the probability of a real input (poles have probability zero by the box density), so any closed-half-plane fixed point is either real or interior.
\end{proof}

To anchor the extended phase at weak disorder ($w\le 3/2$, i.e., $W\le 3$), Supplemental Material~\cite{SupplementalMaterial}, Sec.~3.2, uses sign symmetry of $x=\re g$ at $e=0,\eta>0$. Defining $M=\E(1/y)$, $A=1/(My)$, $B=|g|^2/(My)$, $b=\E B\in[0,1/2]$, $d=1-2b$, and $f=(1-A)/(1+A)$, mixed real-part terms vanish in the recursion for $1/y$, and conditional Jensen on $A_2$ gives
\begin{equation}
  1 \le \frac{\eta+2\E y}{M} + \Bigl(1+\frac{w^2}{3}\Bigr)b + \E[Bf].
  \label{eq:small-w}
\end{equation}
Because $\E B^2\le 1/4$, $0\le\E f\le d$, and $\E f^2\le 2d$, the covariance inequality bounds the final two terms by $249/256$ for $d\le 1/2$ and by $11/16$ for $d>1/2$ whenever $w\le 3/2$. Spectral averaging gives $\E y\le\pi/(2w)$, keeping $M$ uniformly bounded as $\eta\downarrow 0$; thus every zero-height limit is interior for $0<W\le 3$.

\subsection{Power compactness and supercritical exclusion}
\label{subsec:supercritical}

Any interior fixed law at $\eta=0$ lifts to a real fixed law by drawing independent Cauchy variables of location $\re g$ and scale $\im g$ at the leaves (addition convolves scales and negative inversion preserves harmonic measure). For any real solution $X$ of the energy-shifted recursion at $w>\sqrt{2}$ and small $|e|$, the density $q(x)=|x|^{-2}\E\,U_w(e+1/x+X_1+X_2)$ (with $U_w=(2w)^{-1}\ind_{[-w,w]}$) is bounded by $C/(1+x^2)$, and the support fills $\R$, yielding $p(t)\asymp(1+t^2)^{-1}$ (Supplemental Material~\cite{SupplementalMaterial}, Sec.~5).

Conjugating $L_s$ by $(1+x^2)^{-s/2}$ on the real projective line with angular measure $dx/(1+x^2)$ produces an operator whose square is compact and strongly positive for $s$ near $1$, yielding a simple Perron eigenvalue $\lambda_s$ and continuous eigenfunction $f_s(x)\asymp(1+x^2)^{-s/2}$ (denoted $h=f_1$ at $s=1$). At $s=1$, $L_1=C_p J$ on $L^2(\R,dx)$, where $(Jf)(t)=f(1/t)/|t|$ is unitary and $(C_p f)(x)=\int p(x+t)f(t)\,dt$; restricting both variables to $K_L=[-L,-1/L]\cup[1/L,L]$ gives norm convergence of the doubly restricted squares and hence convergence of their Perron roots $\lambda_L\to\lambda$.

\begin{proposition}[No real limit when $2\lambda>1$]
\label{prop:no-real}
Suppose the true positive-height tree laws at $(e,w)$ converge along a subsequence $\eta_k\downarrow 0$ to a real fixed law $X$ with $p(t)\asymp(1+t^2)^{-1}$. Then $2\lambda\le 1$.
\end{proposition}

This plays the role of the quantile and free-energy delocalization criteria of Aizenman and Warzel~\cite{AizenmanWarzel2013} (p.~10, Theorem~2.5 and Proposition~2.6; p.~22, Eqs.~(4.11)--(4.12)), but is tailored directly to the compactly supported box law without requiring unbounded potential support (Supplemental Material~\cite{SupplementalMaterial}, Sec.~5.2).

\begin{proof}[Proof outline]
Normalize $B=\sqrt{\im g}$ by its median $m$. Since $B\ge|g|\max(B_1,B_2)$ and $|g|$ is bounded away from zero in probability, any escaping mass fraction $a\le 1/2$ along a compactified limit satisfies $a\ge 1-(1-a)^2$, forcing $a=0$; likewise mass at zero is at most its square and hence vanishes. Thus a tight joint limit $(X,R)$ exists with $0<R<\infty$ almost surely and
\begin{equation}
  R \ge |X|\max(R_1,R_2).
  \label{eq:R-max}
\end{equation}
Suppose $2\lambda>1$. Fix $L$ so $2\lambda_L>1$ on $K_L$, and thin the kernel $p$ by retaining only the sibling event $\{R_{\mathrm{sib}}\le M\}$ without renormalizing; for large $M$ the thinned operator on $K_L$ retains a positive kernel minimum and Perron root $\lambda_L(0)>1/2$. Reversing and reciprocating every cyclic product $\prod_j p(x_j+1/x_{j+1})|x_{j+1}|^{s-2}dx_{j+1}$ converts the exponent $s-2$ to $-s$, so the operator at $s=1+i\tau$ has the same nonzero spectrum as at $2-s=1-i\tau$. Its analytically continued simple eigenvalue $\lambda_L(\tau)$ is therefore \emph{real} for small real $\tau$, with $2\lambda_L(\tau)>1$, and its eigenfunction $f_\tau$ has phase $O(\tau)$ with $f_0>0$.

Define $k(x,r)=\im[e^{(1+i\tau)r}f_\tau(x)]$ on its first positive lobe around $\tau r=\pi/2$ for $x\in K_L$ and zero elsewhere. A single step changes $r$ by $\log|y|\in[-\log L,\log L]$ and shifts the phase by $O(\tau)$, reaching only the positive lobe or adjacent negative lobes of the uncut function; hence the sibling-thinned update of $k$ dominates $\lambda_L(\tau)k$. Integrating from $-\infty$ to $r$ and shifting right yields an increasing primitive $F(x,r)$ vanishing for $r\le\log M$ and shifted far enough that $F(x,\log R_i+\log|x|)>0$ forces $R_i>M$ on $K_L$. Thus the two events $\{R_1>M,R_2\le M\}$ and $\{R_2>M,R_1\le M\}$ are disjoint, and \eqref{eq:R-max} gives
\begin{equation}
  \E F(X,\log R) \ge 2\lambda_L(\tau)\,\E F(X,\log R).
  \label{eq:lobe-contra}
\end{equation}
Because $p>0$, a path stays inside a fixed subinterval of $(1,L)$ for any finite length with positive probability, ensuring $0<\E F(X,\log R)<\infty$ and contradicting $2\lambda_L(\tau)>1$.
\end{proof}

Combining Proposition~\ref{prop:no-real} with Theorem~\ref{thm:threshold} shows that at every $0<W<W_c$ and $e=0$, every zero-height limit of the tree cavity law is the unique interior fixed point.

\section{Extended Phase: Descent and Adaptive Exterior Projection}
\label{sec:extended}

Fix $0<W<W_c$. We now explain how interior propagation on the tree is transferred to individual eigenstates of $H_N$ to prove Theorem~\ref{thm:extended} (Supplemental Material~\cite{SupplementalMaterial}, Secs.~2, 3.3, 4, and~4.1).

\subsection{Qualitative descent and global edge regularity}
\label{subsec:descent}

Work in a small closed neighborhood of $(0,w)$ at heights $\eta=y/N$ with $y=N\eta$ large and $\eta\le h$. Let $P$ be the empirical distribution of cut-edge cavity Green functions in $G_N$. We invoke the cut, re-pair, and conditional empirical recursion of Ref.~\cite{OpenAI2026} (Secs.~2--3, Lemmas~3.2--3.3, and Proposition~3.4, pp.~12--18): at depths $j\in\{1,2\}$,
\begin{equation}
  W_2(P,F^j P) \le y^{-c}
  \label{eq:emp-rec}
\end{equation}
outside an event of probability $O(y^{-c})$. Crucially, prior to its small-coupling stability step, the derivation of \eqref{eq:emp-rec} in Ref.~\cite{OpenAI2026} uses only bounded degree, finite-rank updates, the positive bounded box density, and the Ward identity; its small-coupling descent theorem is \emph{not} used here. Instead, Proposition~\ref{prop:unique-H} and compactness on the closed disk (uniform potential tails rule out mass at infinity) guarantee an empty annulus of approximate fixed points around the unique interior law.

At a fixed height $h>0$ on a subsequence approaching the interior limit, polynomial approximation of the resolvent and disjoint local explorations place $P$ inside the inner annulus radius with failure probability $O(1/N)$. Decreasing $\eta$ by a fixed factor close to $1$, Schwarz--Pick bounds the single-step move in the disk by less than the annulus width, while \eqref{eq:emp-rec} pulls $P$ back inside the inner radius at each step, with geometric total failure probability $O(y^{-c})$. On this trapped event, choosing the inner radius and $K$ so $P(D>K)<\delta$ with $12\delta<1/2$, the two-level recursion \eqref{eq:two-level} with transport error $Ct^2 y^{-2c}$ reads
\begin{equation}
  P(D>Lt) \le 12\delta\,P(D>t) + C t^2 y^{-2c}
  \quad (C_K\le t\le y^\gamma).
  \label{eq:emp-tail}
\end{equation}
Iterating gives $P(D>y^\gamma)\le C y^{-c'}$. Because the two ends of a typical cut edge decouple at a power rate via double-cut re-pairing, restoring the edge maps its $2\times 2$ compression $Q$ to $Q(I+JQ)^{-1}$ (with $J$ the swap matrix), preserving upper norm and lower imaginary-part bounds up to a power loss. For any sufficiently small $\beta>0$, there exists $b>0$ such that (Supplemental Material~\cite{SupplementalMaterial}, Sec.~3.3, Eq.~(3.4)) Let $f_y$ denote the fraction of edges $e$ for which $\im G_{ee}\ge 2y^{-\beta} I$ or $\|G_{ee}\|\le y^\beta/2$ fails. Then
\begin{equation}
  \Prob\{f_y>y^{-b}\}\le C y^{-b}.
  \label{eq:global-good}
\end{equation}

\subsection{Cutting a tree ball and the two projection bounds}
\label{subsec:projection}

Conditioning on a typical vertex would miss precisely the rare spikes of interest. Instead, fix a radius $\ell\ge 1$ and excise the radius-$\ell$ ball $B_\ell(o)$ around $o$; when it is a tree, it contains $m=3\cdot 2^\ell-2$ vertices (even) and $3\cdot 2^\ell$ pending exit stubs. Pairing the exterior endpoints completes a smaller cubic graph $H_{\mathrm{ext}}$ on $N-m$ vertices with $k=3\cdot 2^{\ell-1}$ marked oriented edges, as shown in Fig.~\ref{fig:participation}(a) for $\ell=1$. In the configuration model, conditional on the internal tree and outside vertex set, the completed matching is uniform and the marked oriented edges form a uniform ordered list without replacement; conditioning on simplicity of $G_N$ costs only a constant factor~\cite{Bollobas} (and non-tree balls have probability $O_\ell(1/N)$).

Retaining the isolated ball as a direct summand, completion changes the Hamiltonian by rank $O_\ell(1)$, shifting the resolvent in trace norm by $O_\ell(1/\eta)$. Since the sum of edge-compression trace norms is at most three times the resolvent trace norm, on the good event of \eqref{eq:global-good} the completed exterior resolvent $G=(H_{\mathrm{ext}}-e-i\eta)^{-1}$ fails the relaxed bounds $\im G_{ee}\ge y^{-\beta}I$, $\|G_{ee}\|\le y^\beta$ on at most $C_\ell(y^{-b}+y^{-1+\beta})$ of its edges. Notice that this fraction condition depends on the \emph{completed exterior graph alone}.

For $G=(H_{\mathrm{ext}}-e-i\eta)^{-1}$ set $T=\sqrt{\eta}\,G$, which obeys the Ward identity $T^*T=\im G$ and $\|T\|^2\le 1/\eta$. Even if a subset $B$ of marked edge blocks is arbitrarily bad or nearly singular, its column space $\mathcal{L}_B=\ran(T_{:,B})$ has dimension at most $2|B|$. Letting $P_B$ be the orthogonal projection onto $\mathcal{L}_B$, at a uniform exterior endpoint (before excluding used edges) $u$ we obtain \emph{two} complementary bounds (Supplemental Material~\cite{SupplementalMaterial}, Sec.~2):
\begin{equation}
  \E_u\|P_B T_{:,u}\|^2 \le \frac{2|B|}{(N-m)\eta},
  \qquad
  \E_u\|P_B \delta_u\|^2 \le \frac{2|B|}{N-m}.
  \label{eq:two-proj}
\end{equation}
The first inequality follows from $\Tr(P_B TT^* P_B)\le\|T\|^2\Tr(P_B)\le 2|B|/\eta$ and controls \emph{destructive interference} in the emitted norm from a new exit into $\mathcal{L}_B$. The second inequality is simply the trace $\Tr(P_B)\le 2|B|$ and controls the \emph{return amplitude} from the bad block $B$ back to $u$ via
\begin{equation}
  |(G_{:,B} z_B)_u| \le \eta^{-1/2}\,\|P_B\delta_u\|\,\|T_{:,B} z_B\|.
  \label{eq:return}
\end{equation}
Crucially, both \eqref{eq:two-proj} and \eqref{eq:return} remain valid regardless of how large or singular the compression on $B$ may be.

\subsection{Adaptive discarding and root-independent witnesses}
\label{subsec:adaptive}

Fix a deterministic box center $e$, a dyadic height $t\le N$, $y=t^{1/2}$, $\eta=y/N$, $a=y^{-\beta}$ ($\beta<1/32$), and $r=y^{-1/8}$. Consider any eigenstate $\psi$ with $|\lambda-e|\le 1/N$ and $p_o\ge t/N$. Normalizing $u=\psi_{\mathrm{ext}}/\psi(o)$, denoting the interior parent amplitude of exit $i$ by $a_i$ in the same units, and setting the boundary source $z_i=u_{i'}-a_i$ ($i'$ being the paired partner of $i$), the eigen-equation on $H_{\mathrm{ext}}$ gives
\begin{equation}
  u = Gz + (\lambda - e - i\eta)Gu,
  \qquad
  \|Tz\| \le 3\sqrt{\eta}\,\|u\| \le 3 y^{-1/2}.
  \label{eq:ext-eig}
\end{equation}
For any endpoint with $\|G_{ee}\|\le y^\beta$, the row Ward identity bounds $|u_i-(Gz)_i|\le 2y^{\beta/2-1/2}$.

Initialize $B=\emptyset$ and iteratively discard marked edges whenever any of three rules applies:
\begin{enumerate}
  \item discard an edge failing the relaxed diagonal-block bounds ($\im G_{ee}\ge aI$, $\|G_{ee}\|\le a^{-1}$);
  \item discard a remaining edge with an endpoint $i$ violating $\|P_B T_{:,i}\|\le r$ or $\|P_B\delta_i\|\le\sqrt{\eta}\,r$;
  \item discard both of two remaining diagonally good edges having any cross entry exceeding $r$ in modulus.
\end{enumerate}
Expose only the newly named labels along any prescribed history of distinct marked edges. On the completed-exterior fraction bound, Rule~1 has conditional cost $C_\ell y^{-c_0}$; Rule~2 has cost $C_\ell/(yr^2)$ by \eqref{eq:two-proj}; and Rule~3 has cost $C_\ell/(yar^2)$ by exposing one good edge and applying its row Ward bound. Sampling without replacement modifies conditional probabilities by at most a bounded factor. Summing over the finitely many histories yields, for a constant $c_0>0$ independent of $\ell$ (Supplemental Material~\cite{SupplementalMaterial}, Sec.~4, Eq.~(4.2)),
\begin{equation}
  \Prob\bigl\{|B|\ge j,\;\text{exterior bound holds}\bigr\}
  \le C_\ell y^{-c_0\lceil j/2\rceil}.
  \label{eq:B-tail}
\end{equation}

At termination, the retained endpoints $S$ satisfy the projected Gram lower bound
\begin{equation}
  T_S^*(1-P_B)T_S \ge (a - C_\ell r - C_\ell r^2)I \ge \frac{a}{2}\,I.
  \label{eq:gram}
\end{equation}
Projecting \eqref{eq:ext-eig} onto $(1-P_B)$ gives $\|z_S\|\le C y^{-1/2}a^{-1/2}$, hence $\|T_{:,B} z_B\|\le C_\ell y^{-1/2}a^{-1}$. Inequality \eqref{eq:return} then bounds every return $(G_{:,B} z_B)_i$ for $i\in S$ by $r\|T_{:,B} z_B\|$, while $\|G_{SS}\|=O_\ell(a^{-1})$, forcing $u_i,z_i,a_i=o(1)$ uniformly on every retained edge in $S$.

On the other hand, starting with amplitude $1$ at the root $o$, the deterministic eigen-equation implies that from any vertex of amplitude at least $c$, in each of its two forward branches either the child has amplitude at least $c/[2(1+w+|\lambda|)]$ or one of its two grandchildren has amplitude at least $c/4$. Iterating over disjoint subtrees through depths $\ell,\ell+1$ produces at least $2^{\lfloor \ell/2\rfloor}$ exit stubs carrying bounded-below amplitudes; for large $t$, every such stub must be discarded, forcing $|B|\ge 2^{\lfloor \ell/2\rfloor-1}$. Choosing $\ell$ fixed and sufficiently large makes the bound \eqref{eq:B-tail} at most $C_\ell t^{-3}$.

The decisive feature of this event is that it supplies a \emph{necessary witness depending solely on the graph and exterior potentials}, completely independent of the root potential $V_o$ (Supplemental Material~\cite{SupplementalMaterial}, Sec.~4.1). Cover $I_\epsilon=[-\epsilon,\epsilon]$ by $O(N\epsilon+1)$ boxes of width $1/N$. Since the integrated density of states $\nu(I_\epsilon)\ge c|I_\epsilon|$ in the interior regime and normalized empirical level counts converge in probability to $\nu(I_\epsilon)$, conditioning on nonemptiness and on count $\ge N\nu(I_\epsilon)/2$ costs $o(1)$ at fixed $\epsilon$. Require the global event \eqref{eq:global-good} simultaneously at all dyadic $t\in[T,N]$ in each box; a union bound gives failure probability $O(T^{-b/2})$, and Cauchy--Schwarz with one-site interlacing (which bounds the second moment of a box's level count) shows that the expected level count times the bad-box indicator for each box is $O(T^{-b/4})$. On a good box, conditional on the root-independent exterior witness of probability $O_\ell(t^{-3})$ (keeping the completed-exterior fraction bound inside the witness when dropping the original global event), exact one-site spectral averaging over $V_o\sim\mathrm{Unif}[-w,w]$ bounds the expected sum of $p_o$ over the box by $1/(2wN)$. Adding non-tree balls of probability $O_\ell(1/N)$, summing over sites and boxes, and dividing by $N\nu(I_\epsilon)/2$ gives
\begin{equation}
  \E\Bigl[\ind_{\mathrm{retained}} \sum_{o:\,Np_o\ge t} p_o\Bigr]
  \le C_\ell(t^{-3} + N^{-1}).
  \label{eq:dyadic-tail}
\end{equation}
Multiplying by $2t$ and summing over dyadic $t\in[T,N]$ yields a uniform bound (the $N^{-1}$ term sums to $O_\ell(1)$, while $Np_o<T$ contributes at most $T$). Choose $T$ first to make the omitted level probability small; then apply Markov at fixed $T$. This proves $NP_2(\psi_*)=O_p(1)$, hence $P_2\xrightarrow{p}0$ and $(D_1,D_2)\xrightarrow{p}(1,1)$, establishing Theorem~\ref{thm:extended}.

\section{Strictly Localized Phase: Tilted Switching and Palm Conversion}
\label{sec:localized}

Now fix $W>W_c$, or more generally any parameter pair $(e,w)$ near the band center with $w\ge 5$ and $2\lambda(W,e)<1$. Coupling four leaves maximally and replacing them one by one shows that the two-step real cavity update is a strict total-variation contraction for $w\ge 5$, with Lipschitz constant $4[1+\log(2w^2)]/w^2<1$ (Supplemental Material~\cite{SupplementalMaterial}, Sec.~6, Eq.~(6.1)). Hence the real fixed law $q$ is unique and continuous in total variation, and $\lambda(W,e)$ is continuous.

Furthermore, when $2\lambda\le 1$, the inverse columns \eqref{eq:branch-column} on the stationary real tree are square-summable almost surely (Sec.~\ref{sec:critical}). Because $(H_{\mathrm{tree}}-e)u=\delta_o$ has almost surely no $e$-eigenvector by spectral averaging, the unique square-summable column $u$ is determined by the tree potentials alone. This rules out any interior fixed law: its Cauchy lift would produce a nondegenerate conditional root law given the potential tree and interior messages, contradicting determination by the potentials (Supplemental Material~\cite{SupplementalMaterial}, Sec.~5.1). Choose $s<1$ close enough to $1$ that $2\lambda_s<1$, with positive eigenfunction $f_s(x)\asymp(1+x^2)^{-s/2}$.

\subsection{Tilted switching versus ordinary empirical recursion}
\label{subsec:tilted}

A central difficulty in proving finite-graph localization from a real tree limit is that the diagonal Green function can converge to a real law while the full column norm diverges on a rare event of vanishing unweighted probability. Consequently, an unweighted exceptional probability from the ordinary empirical recursion \eqref{eq:emp-rec} cannot simply be multiplied by a fractional moment of the column norm.

To overcome this, take any sequence $N\to\infty$, $\eta\to 0$, $N\eta\to\infty$, sample a uniform oriented edge from $i$ to its parent $j$, and set $g_i=G^{[ij]}_{ii}$ and $R_i=\|G^{[ij]}\delta_i\|_2$ in the graph with edge $(i,j)$ deleted. Let $M=\E[R_i^s]$ (bounded below by a positive constant via the operator norm) and work under the \emph{tilted probability measure} with Radon--Nikodym density $R_i^s/M$ (Supplemental Material~\cite{SupplementalMaterial}, Sec.~6.1). The following estimates replace the unweighted recursion:

\emph{Local domination.} Condition on the graph, marks, and all potentials outside a bounded vertex set $S$. For any bounded graph-only modification on $S$, multiplying a resolvent column by the Schur-complement determinant $Q$ on $S$ gives a vector-valued multiaffine polynomial $P$, while $Q$ is scalar multiaffine. Integrating $|Q|^{-s'}$ ($s<s'<1$) one coordinate at a time against $C\max(|a|,|b|)^{-s'}$ and applying H\"older's inequality yields
\begin{equation}
  \E_S[U^s \ind_A] \le C(\Prob_S A)^\delta\,\E_S[U^s]
  \label{eq:local-dom}
\end{equation}
for every column norm $U$ on $S$. Thus compression norms remain tight under every such tilt, all bounded modifications on finitely many explored vertices have comparable moments $O(M)$, and $o(M)$-mass events transfer between reference and modified weights.

\emph{Small cross entries and weight movement.} Across independently sampled bounded exploration groups, cross entries still vanish under every local tilt (by the Ward identity on a truncated tight diagonal combined with \eqref{eq:local-dom}), and double-cut re-pairing decouples endpoints of a cut and former neighbors of an isolated star. Whenever an update on $S$ has small pre-update entries to the tilt vertex $i$, the column difference is bounded by $C\sum_{j\in S} U'_j \|G_{Si}\|$, so its $s$-power shifts by $o(M)$ in $L^1$. In particular, a single-cut child weight can be replaced by an isolated-parent weight, and remote potentials can be resampled at $o(M)$ cost.

\emph{Empirical recursion under tilt.} Unlike the distinguished tilt vertex $i$, an independent freshly sampled cavity observation is far from $i$. Switching its two children to fresh far edges and resampling its root potential preserves the distinguished tilt up to $o(M)$, giving
\begin{equation}
  \E_{\mathrm{tilt}}\bigl[a(P)\{Pf - (FP)f\}\bigr] \longrightarrow 0
  \label{eq:tilted-rec}
\end{equation}
for all bounded continuous disk tests $f$ and bounded continuous $a(P)$. Because $q$ is the sole fixed point on $\overline{\HH}$, the \emph{background} empirical cavity law $P$ converges in tilted probability to the real law $q$. Critically, however, the distinguished tilted mark $g_i$ need not follow $q$, and its imaginary part $\im g_i=\eta R_i^2$ need not vanish under tightness of $g_i$ alone.

\subsection{Excluding divergence by complex path telescoping}
\label{subsec:no-div}

Suppose for contradiction that $M\to\infty$ along a sequence with $N\eta\to\infty$ (Supplemental Material~\cite{SupplementalMaterial}, Sec.~6.2). At a uniform cavity root $v$ with children $i,j$, writing hats for quantities with $v$ isolated, the Schur formula gives
\begin{equation}
  R_v \le |g_v|(1 + \widehat{R}_i + \widehat{R}_j),
  \quad
  g_v = (V_v - z - \widehat{g}_i - \widehat{g}_j - 2\widehat{G}_{ij})^{-1}.
  \label{eq:schur-R}
\end{equation}
Under the $i$-tilt, moving the weight to the isolated column and switching the sibling edge $j$ to a fresh edge yields a subsequential limit $(g_i,\widehat{g}_j,V_v)\Rightarrow\mu\otimes q\otimes U_w$, where $\mu$ is a probability law on $\overline{\HH}$ (no mass at infinity by \eqref{eq:local-dom}). Raising \eqref{eq:schur-R} to power $s$, testing against a nonnegative compactly supported continuous $f$, and dividing by $M\to\infty$ (dropping the $1/M$ term) gives
\begin{equation}
  \mu f \le 2 \int_{\overline{\HH}} \mu(dx) \int_{\R} p(t)\,|t-x|^{-s} f\bigl((t-x)^{-1}\bigr)\,dt.
  \label{eq:complex-subsol}
\end{equation}
Iterating \eqref{eq:complex-subsol} with monotone cutoffs produces $1\le 2^k\int \mu(dx)\,L_s^k 1(x)$ for the complex extension of $L_s$. Even when $x\in\overline{\HH}$ is genuinely complex, along any real path $t_1,\dots,t_k$ the product of the $k$ successive reciprocals telescopes via $2\times 2$ fractional-linear matrices to the reciprocal of a \emph{real} affine function $ax+b$. Since $|ax+b|\ge |a\re x+b|$,
\begin{equation}
  L_s^k 1(x) \le L_s^k 1(\re x) \le C_s \lambda_s^{k-1} f_s(\re x).
  \label{eq:telescope}
\end{equation}
This contradicts $2\lambda_s<1$ for large $k$. By diagonal extraction, there exists a \emph{fixed} $y_0<\infty$ such that $M=\E[R_i^s]$ remains bounded at $\eta=y_0/N$ for all large $N$ (and uniformly along converging strictly localized energies).

\subsection{Spatial tightness and exact root-level Palm conversion}
\label{subsec:palm}

At $\eta=y_0/N$, tightness of column norms restores vanishing unweighted cross entries via $R_i^2/N$. Enriching each empirical cavity mark with the norms $U_r$ outside the radius-$r$ ball in the cut graph ($U_{-1}=R$), any subsequential limit satisfies $U_r\le |X|(U_{r-1,1}+U_{r-1,2})$ conditionally on the empirical law. Passing to the decreasing tail $U_\infty$ gives $\E[f_s(X)U_\infty^s]\le 2\lambda_s\E[f_s(X)U_\infty^s]$, forcing $U_\infty=0$ almost surely (Supplemental Material~\cite{SupplementalMaterial}, Sec.~6.3). Thus the positive-height columns are spatially tight and converge in $\ell^2$ to the unique tree inverse columns, jointly on the three independent branches of a deleted full root.

To pass from $\eta=y_0/N$ to the real axis $\eta=0$, we avoid assuming a finite-volume cutoff ansatz (compare Rizzo, Tarzia, and Vecchiarelli~\cite{RizzoTarziaVecchiarelli2026}, p.~3, Fig.~1, and Eqs.~(8)--(11)). Instead, Wegner averaging bounds the probability of an eigenvalue within $a/N$ of $e$ by $Ca$. On the complement, spectral expansion bounds the real column norm by $(1+y_0/a)$ times the positive-height norm, and the difference $G(e)\delta_o - G(e+i\eta)\delta_o = -i\eta G(e)G(e+i\eta)\delta_o$ vanishes by splitting the intermediate sum at a large fixed ball (controlled by tightness) and its exterior (controlled by $y_0/a$ times the positive-height tail), proving real $\ell^2$ convergence.

Finally, let $H^{(o)}$ be the minor with vertex $o$ deleted and $a_o$ its adjacency vector to $o$, and set
\begin{equation}
  b = (H^{(o)}-e)^{-1} a_o,
  \quad
  v_* = e + a_o^* b,
  \quad
  u = \frac{(1,-b)}{\sqrt{1+\|b\|^2}}.
  \label{eq:palm-vars}
\end{equation}
Holding all data outside $o$ fixed, each eigenvalue $\lambda$ moves monotonically with $V_o$ at exact Feynman--Hellmann speed $\partial\lambda/\partial V_o = |\psi_\lambda(o)|^2 = p_o(\lambda)$. Between poles of $H^{(o)}$, the condition $\lambda=e$ is precisely the scalar equation $V_o=v_*$. Changing variables from $V_o\sim\mathrm{Unif}[-w,w]$ to $e$ yields the exact root-level Palm identity for any bounded sign-invariant eigenstate functional $F$ (Supplemental Material~\cite{SupplementalMaterial}, Sec.~6.4, Eq.~(6.4)):
\begin{equation}
  \E\Bigl[\sum_{\lambda\in I} p_o(\lambda)\,F(\psi_\lambda)\Bigr]
  = \frac{1}{2w} \int_I \E\bigl[\ind_{\{|v_*|\le w\}}\,F(u)\bigr]\,de.
  \label{eq:palm}
\end{equation}
Notice why \emph{no extra inverse-norm weight} $(1+\|b\|^2)^{-1}$ enters \eqref{eq:palm}: the Jacobian $\partial\lambda/\partial V_o=p_o(\lambda)$ cancels the root weight, and summing \eqref{eq:palm} over all $N$ vertices gives $\sum_{o=1}^N p_o(\lambda)=1$ per eigenstate. At fixed $I$, dividing by $N\nu(I)$ (since the empirical level count divided by $N$ converges in $L^1$ to $\nu(I)>0$) and inserting the $\ell^2$ convergence of the three independent deleted-root branches $b=(b_1,b_2,b_3)$—with $v_*=e+X_1+X_2+X_3$ having zero boundary probability at $|v_*|=w$---gives a ratio of energy integrals: the integral of the accepted tree expectation of $F$ divided by the integral of its acceptance probability. Shrinking $I$ to zero using continuity on the strict side identifies the limiting law of $P_2(\psi_*)$ as $\Pi_W$ in \eqref{eq:PiW} conditional on \eqref{eq:root-cond}. Since all but mass $\delta$ lies in a fixed ball with high probability, $S_1(\psi_*)\le\log 2+\log|B_r|+\delta\log N$, yielding $(D_1,D_2)\xrightarrow{p}(0,0)$ and completing Theorem~\ref{thm:localized}.

\section{Locating the Transition and Certifying Both Signs}
\label{sec:signs}

Because the box potential has sharp endpoints and cubic branching is $2$, the smooth-density and large-degree hypotheses of Aggarwal and Lopatto~\cite{AggarwalLopatto2025} (pp.~3--4 and 7--11, Definition~1.1, Theorem~1.3, Eqs.~(1.7)--(1.14), and Lemma~2.7) do not apply directly. We instead exclude $2\lambda=1$ outside $w\in(8.25,15)$ ($W\in(16.5,30)$) and certify strict negative signs for both the disorder derivative and the band-center energy curvature at every putative zero in $[8.25,15]$ (Supplemental Material~\cite{SupplementalMaterial}, Sec.~7).

\subsection{Exclusion away from the crossing}
\label{subsec:away}

For $w\le 1.5$, Sec.~\ref{subsec:isolation} already ensures an interior limit. On $1.5\le w\le 4$, testing $L_1$ against $h(x)=(c^2+x^2)^{-1/2}$ ($c=1.5$) with outward-rounded monotone rectangular sums on bins of width $0.05$ and the CDF lower bound $(1-1/(wt))_+$ yields $L_1 h(x)/h(x)\ge 0.572181>1/2$ on $0\le x\le 9$, while convexity on $x\ge 9$ retaining $|X|\le 4$ gives $(1-1/6)/c=5/9>1/2$, proving $2\lambda>1$ for every symmetric real candidate (Supplemental Material~\cite{SupplementalMaterial}, Sec.~7.1).

For $w\ge 4$, rescale $x=X/w$ with $\alpha=w^{-2}$, so $x=\alpha/(U-x_1-x_2)$ ($U\sim\mathrm{Unif}[-1,1]$). Let $q$ denote the density of $x$, set $p(s)=\Prob(|s+x|\le 1)$, $(Jh)(t)=h(\alpha/t)/|t|$, and
\begin{equation}
  (Kh)(x) = \int_{\R} p(x+t)\,(Jh)(t)\,dt,
  \qquad
  \rho = \spr(K) = 2w\lambda.
  \label{eq:scaled-K}
\end{equation}
Using $p(s)\ge [1-\alpha/(1-s^2)]_+$ on $|s|<1$ and discretizing onto the $840$ exponential cells with endpoints $3(1.01)^j$ ($-840\le j\le 0$), an integer-arithmetic verification of $Mv - w_+ v>0$ for a downward-rounded nonnegative matrix $M$ and positive integer trial vector $v$ certifies positive absolute margins above $0.0355$, $0.0135$, and $0.0071$ on the half-width intervals $[4,7]$, $[7,8]$, and $[8,8.25]$, respectively. Thus $2\lambda>1$ throughout $1.5\le w\le 8.25$ ($3\le W\le 16.5$) for symmetric real candidates, without needing uniqueness below $w=5$.

Conversely, for $w\ge 15$ ($W\ge 30$), on the compact reciprocal truncations, log-convexity of $\lambda_s$ in $s$ (by H\"older on products) and reversal symmetry around $s=1$ imply $\lambda_1\le\lambda_s$ for their Perron roots; passing to the limit at $s=1$ after evaluating the one-site integral bound $\lambda_s\le w^{-s}/(1-s)$ at $s=5/8$ gives $\lambda_1\le\frac{8}{3}\cdot 15^{-5/8}<1/2$, so $2\lambda<1$ for all $W\ge 30$.

\subsection{Variational formulas and the two sign tests}
\label{subsec:var-signs}

Fix any putative zero $w\in[8.25,15]$ where $\rho=w$. Keep the scaling fixed at $w$, vary the scaled box to $[-r,r]$, and shift the scaled energy by $\delta=e/w$, so $x=\alpha/(U_r-\delta-x_1-x_2)$ and $p(s)=r^{-1}\Prob(|s+\delta+x|\le r)$. Normalize the positive even eigenfunction of $K$ at $(r,\delta)=(1,0)$ by $\sup h=1$, and put
\begin{equation}
  \begin{aligned} k&=Jh, & B(s)&=\int_{-1}^1 k(s-t)\,dt,\\
  F&=k*k, & A(s)&=\int_{-1}^1 F(s-t)\,dt.\end{aligned}
  \label{eq:BF-def}
\end{equation}
Because $J$ is self-adjoint and the kernel before $J$ is symmetric, $k$ is the left eigenfunction of $K$, and $\int qA=w\langle k,h\rangle$. Write dots for $\delta$-derivatives, $\nu=\dot{q}$ (odd), $d=\dot{h}$ (odd, normalized against $k$), and $b=q*B'+\int B(\cdot+t)\nu(dt)$, so $wd=b+Kd$.

The two-step $L^1$ contraction for the linearization of \eqref{eq:real-cavity} on zero-mass signed measures makes $q$ and $p$ differentiable in $L^1$, hence $K$ differentiable in $L^2$-operator norm (via Young's inequality and $\|J\|=\alpha^{-1/2}$). Simplicity of the isolated eigenvalue yields the first variation for $d$; pairing the exact eigenvalue equation with the fixed left eigenfunction $k$ extracts the second-order Taylor coefficient in $\delta$ using only the second variation $\ddot{q}A$ against the fixed even test $A$. The two exact sign formulas are (Supplemental Material~\cite{SupplementalMaterial}, Sec.~7.2, Eq.~(7.1))
\begin{align}
  \rho_r \langle k,h\rangle
  &= 2\E F(1+x) - \E A(x) + q_r A,
  \label{eq:sign-r}\\
  \rho_{\delta\delta} \langle k,h\rangle
  &= 2\E F'(1+x) + 2\nu A' + \ddot{q} A + 2\langle Jd,b\rangle,
  \label{eq:sign-delta}
\end{align}
where $q_r$ denotes the width derivative of the law and the first term in \eqref{eq:sign-delta} is understood distributionally near $1+x=0$ via integration by parts. To certify both $\rho_r<0$ and $\rho_{\delta\delta}<0$ at every candidate crossing in $w\in[8.25,15]$, we partition $[8.25,15]$ into $675$ cells $[w_-,w_+]$ of length $0.01$ with $a=w_-^{-2}\le 16/1089<0.0147$, and control each piece by outward-rounded analytic bounds (Supplemental Material~\cite{SupplementalMaterial}, Secs.~7.3--7.6):

\emph{1. Envelopes and direct curvature.} An explicit split of $wxh(x)$ at $u=(x-1)/2$ proves $\sup|x|h(x)\le 1.25$. Bootstrapping the central mass $B(0)$ gives $B(0)\ge w-0.01$ and $h\ge 0.95$ on $[-0.1,0.1]$, leading to $0.90/t^2\le -k'(t)\le 1.04/t^2$ for $t\ge 0.2$ and sharp two-sided bounds on $F(s),F'(s)$ for $s\ge 0.4$. In particular, $-F'(s)$ admits a positive convex lower bound on $[0.4,1.6]$; retaining $|x|\le 0.6$ in $2\E F'(1+x)$ and integrating by parts on $|1+x|<0.4$ (using monotonicity of $q$ on $[0.125,\infty)$) bounds $-2\E F'(1+x)$ from below by a dominant positive direct-curvature term $\mathcal{I}_{\mathrm{dir}}$.

\emph{2. Self-consistent bounds on the odd measure derivative $\nu=\dot{q}$.} Differentiating the recursion yields $\mu_{\mathrm{new}}=\sigma+2P^*\mu$, where $P_v=\Law(\alpha/(U-x_1-v))$ and $\sigma$ is half the difference of the two endpoint box pushforwards. Pairing opposite shifts $2P^*\mu=\int(P_v-P_{-v})\mu(dv)$ \emph{before} taking total variation, bounding the central first moment via $\E[S_0^2;|S_0|\le 0.5]\le 4a$ (where $S_0=x_1+x_2$), and splitting $q*\mu$ into three regions for $|x|\ge c=0.05$ establish the invariant-ball enclosure (Supplemental Material~\cite{SupplementalMaterial}, Sec.~7.4, Eq.~(7.3))
\begin{equation}
  \begin{gathered}\|\nu\|_{\TV} \le 1+4.1a,\qquad
  \int_{|x|\le c} |x|\,|\nu|(dx) \le 1.7a,
  \\
  |\nu(x)| \le \frac{0.04a}{x^2}\quad(|x|\ge c).\end{gathered}
  \label{eq:nu-bounds}
\end{equation}
The feedback mass is at most $4.040a$, the central moment at most $1.684a$, and the tail density at most $0.020a/x^2$. Integrating \eqref{eq:nu-bounds} against $|A'|$ gives an explicit upper bound $\mathcal{E}_{\mathrm{mix}}$ on $|2\nu A'|$.

\emph{3. Dual equation differentiating past the box edges.} To evaluate $\ddot{q}A$ and $q_r A$ without differentiating step-function box edges directly inside $q$, define $TD(s)=\frac{1}{2}\int_{s-1}^{s+1} D(\alpha/t)\,dt$ and $PD=q*TD$, and solve the dual equation $D=A+2PD$ ($D(0)=0$) on even functions modulo constants. Contracting $2P$ in the weighted norm $|D(x)|\le C\min(4x^2,1)$, $|D'(x)|\le D_1|x|$ ($|x|\le 0.5$), with $M$ the upper bound on $A$ of Supplemental Sec.~7.3, $C=1.4M$, and local slope parameter $D_1=C/2$, makes $q*TD$ and $f*TD$ ($f=q*q$) twice differentiable near zero by integrating by parts outside $|s|\le 0.75$. Subtracting the perturbed and base fixed-law identities cancels linear terms and yields
\begin{align}
  \ddot{q}A
  &= (f*TD)''(0) + 4\int (q*TD)'(x)\,\nu(dx) \nonumber\\
  &\quad + 2\iint TD(x+y)\,\nu(dx)\,\nu(dy),
  \label{eq:dual-ddq}
\end{align}
and $q_r A=\E[D(\alpha/(1-S_0))-TD(S_0)]$, furnishing explicit upper bounds $\mathcal{E}_{\mathrm{dual}}$ on $|\ddot{q}A|$ and $0.15M$ on $|q_r A|$ (Supplemental Material~\cite{SupplementalMaterial}, Sec.~7.5).

\emph{4. Odd eigenfunction response.} Bounding $|b(x)|\le H|x|$ on $|x|\le 0.2$ and $j_p=\int_{0.2}^\infty |b(x)|x^{-p}\,dx$ ($p=1,2$) gives coupled linear inequalities for $l_d=\sup_{0<x\le 0.2}|d(x)|/x$ and $I_d=\int_{0.2}^\infty |d(x)|x^{-1}\,dx$:
\begin{align}
  w I_d &\le j_1 + \log(11)(I_d + 0.2\,l_d), \nonumber\\
  w l_d &\le H + \frac{2a l_d}{0.16} + 4Q(0.4)(I_d + 0.2\,l_d),
  \label{eq:odd-resp}
\end{align}
with $Q(t)=a/(2t^2)$. Splitting the pairing $2|\langle Jd,b\rangle|$ at $x=\sqrt{\alpha}$ and reflecting $(0,\sqrt{\alpha})$ via $x\mapsto\alpha/x$ produces an explicit upper bound $\mathcal{E}_{\mathrm{odd}}$ (Supplemental Material~\cite{SupplementalMaterial}, Sec.~7.6).

\begin{table}[t]
\caption{Certified lower margins across all $675$ consecutive half-width cells $[w_-,w_+]$ of length $0.01$ covering $w\in[8.25,15]$ ($W\in[16.5,30]$), rounded downward to nine decimal places. The disorder and energy margins bound the numerators $-\rho_r\langle k,h\rangle$ and $-\rho_{\delta\delta}\langle k,h\rangle$ in \eqref{eq:sign-r}--\eqref{eq:sign-delta} prior to division by $\langle k,h\rangle>0$.}
\label{tab:margins}
\begin{ruledtabular}
\begin{tabular}{lr}
Certified quantity & Lower margin \\
\hline
Dual derivative consistency & $5.106381499$ \\
Negative width numerator ($-\rho_r\langle k,h\rangle$) & $5.355884422$ \\
Negative energy numerator ($-\rho_{\delta\delta}\langle k,h\rangle$) & $0.828467424$
\end{tabular}
\end{ruledtabular}
\end{table}

All sign decisions are executed in exact integer and rational arithmetic without floating-point rounding assumptions (Supplemental Material~\cite{SupplementalMaterial}, Sec.~7.7). Logarithms are reduced by powers of $2$ to $[1,2]$ and evaluated by the $20$-term series $2\sum_{j=0}^{19} t^{2j+1}/(2j+1)$ ($t=(x-1)/(x+1)$) with tail $\le 2|t|^{41}/[41(1-t^2)]$, adding $10^{-18}$ before outward rounding to multiples of $10^{-12}$ (and taking reciprocal arguments when negative logarithms enter with a minus sign). Table~\ref{tab:margins} records the smallest margins over all $675$ cells. In particular, the minimum certified lower bound on the negative energy-curvature numerator $\mathcal{I}_{\mathrm{dir}}-\mathcal{E}_{\mathrm{mix}}-\mathcal{E}_{\mathrm{dual}}-\mathcal{E}_{\mathrm{odd}}$ occurs on the half-width cell $[8.25,8.26]$, where the four outward-rounded components are
\begin{align}
  \mathcal{I}_{\mathrm{dir}} &\ge 14.605751488, &
  \mathcal{E}_{\mathrm{mix}} &\le 3.475651572, \nonumber\\
  \mathcal{E}_{\mathrm{dual}} &\le 3.980156090, &
  \mathcal{E}_{\mathrm{odd}} &\le 6.321476404,
  \label{eq:worst-cell}
\end{align}
yielding the certified lower margin $0.828467424$ (computed before rounding the four components to nine decimal places) prior to dividing by $\langle k,h\rangle>0$.

By continuity of $\lambda(W)$ and the opposite signs at $W=16.5$ and $W=30$, a root exists in $(16.5,30)$. Since every root satisfies $\rho_r<0$, the root $W_c=2w_c$ is unique, and $\rho_{\delta\delta}<0$ at $W_c$ places every sufficiently close nonzero energy $0<|e|\le e_0$ strictly in the localized phase $2\lambda(W_c,e)<1$, completing Theorem~\ref{thm:threshold}.

\section{Critical Boundary Control and Order of Limits}
\label{sec:critical}

At $W=W_c$ ($2\lambda=1$), the first moment $\E[h(X)R_\infty]$ is no longer controlled by strict contraction. Two mechanisms—uniform square-summability from Euclidean norm loss and critical reversed-path oscillation—combine with the negative energy curvature of Theorem~\ref{thm:threshold} to prove Theorem~\ref{thm:critical} in the prescribed double limit (Supplemental Material~\cite{SupplementalMaterial}, Secs.~5.1 and~8).

\subsection{Uniform square-summability through equality}
\label{subsec:unif-l2}

Let $R_n$ denote the $\ell^2$ norm of the first $n$ generations of the stationary real inverse column \eqref{eq:branch-column}: $R_0=0$ and
\begin{equation}
  R_n = |X|\sqrt{1 + R_{n-1,1}^2 + R_{n-1,2}^2}.
  \label{eq:Rn-rec}
\end{equation}
In contrast to approaches invoking a power-tail ansatz (compare Rizzo and Tarzia~\cite{RizzoTarzia2024}, p.~4, Eqs.~(12)--(17), which study the real recursion, linearized imaginary response, and half-exponent symmetry), we exploit the elementary Euclidean loss inequality
\begin{equation}
  \sqrt{1+a^2+b^2} \le 1 + a + b - (2-\sqrt{2})\min(a,b)
  \label{eq:euclid-loss}
\end{equation}
for all $a,b\ge 0$. Multiplying \eqref{eq:Rn-rec} by $h(X)$ and using the exact adjoint identity $\E[h(X)|X|\,R_{n-1,i}]=\lambda\,\E[h(X_i)R_{n-1,i}]$ from \eqref{eq:L-def} yields
\begin{align}
  \E[h(X)R_n]
  &\le C + 2\lambda\,\E[h(X)R_{n-1}] \nonumber\\
  &\quad -(2-\sqrt{2})\E[h(X)|X|\min_{i=1,2} R_{n-1,i}].
  \label{eq:loss-ineq}
\end{align}
Whenever $2\lambda\le 1$, monotonicity $R_n\ge R_{n-1}$ absorbs the $2\lambda$ term and bounds the last expectation by $C/(2-\sqrt{2})$ uniformly in $n$. On $\{|X_1|,|X_2|\le K\}$, $h(X)|X|$ is bounded below by $c/(1+K)$, so independence of the two children yields (Supplemental Material~\cite{SupplementalMaterial}, Sec.~5.1, Eq.~(5.2))
\begin{equation}
  \Prob(R_n>t) \le \frac{1}{wK} + C\sqrt{\frac{1+K}{t}},
  \label{eq:unif-tail}
\end{equation}
uniformly across compact parameter families up to and including $2\lambda=1$. Hence $R_\infty=\lim_{n\to\infty} R_n<\infty$ almost surely even at $W=W_c$.

Now fix $\epsilon\in(0,e_0)$ at $W=W_c$. By Theorem~\ref{thm:threshold}, every nonzero energy $e\in I_\epsilon\setminus\{0\}$ is strictly localized ($2\lambda(W_c,e)<1$). Because $\{0\}$ has Lebesgue measure zero in the exact Palm integral \eqref{eq:palm}, taking $N\to\infty$ first at fixed $\epsilon$ applies the strict-localization convergence of Sec.~\ref{sec:localized} at almost every $e\in I_\epsilon$. Integrate the fixed-energy limits of the entropy and IPR tests by bounded convergence. Spatial tightness at each strict energy gives $D_1,D_2\to0$ at fixed window, while the uniform branch bound \eqref{eq:unif-tail} keeps $1/P_2$ tight as $\epsilon\downarrow0$ since the insertion probability stays positive.

\subsection{Excluding escaping shells by path-tilted oscillation}
\label{subsec:oscillation}

Identifying the exact limiting law $\Pi_{W_c}$ requires proving that no residual norm mass escapes to shells receding to infinity as $e\to 0$; that is, any subsequential limit $\widetilde{R}$ of the strictly localized norms $R_\infty(e)$ as $e\to 0$ must equal the minimal critical norm $R_\infty(0)=\lim_{n\to\infty} R_n(0)$ almost surely (Supplemental Material~\cite{SupplementalMaterial}, Sec.~8).

Define the Euclidean loss function
\begin{equation}
  L(a,b) = a + b - \sqrt{1+a^2+b^2} \ge -1,
  \label{eq:L-loss}
\end{equation}
which is \emph{strictly increasing} in both $a\ge 0$ and $b\ge 0$. At criticality ($2\lambda=1$), the exact recursion \eqref{eq:Rn-rec} yields
\begin{equation}
  \E\bigl[h(X)(R_n - R_{n-1})\bigr]
  = -\E\bigl[h(X)|X|\,L(R_{n-1,1},R_{n-1,2})\bigr].
  \label{eq:crit-id}
\end{equation}
We show that the left-hand side of \eqref{eq:crit-id} tends to $0$ as $n\to\infty$. Since $R_n^2-R_{n-1}^2=\sum P^2$ summed over the $2^{n-1}$ vertices in shell $n$ (where $P$ is the absolute product of the $n$ cavity factors from the root through that shell-$n$ vertex), $R_n-R_{n-1}\le\sum P\cdot(P/R_n)$. Listing the $n$ factors along a path in \emph{reverse} order $x_0,\dots,x_{n-1}$ (from leaf to root) and setting $S_j=\sum_{i<j}\log|x_i|$ ($S_0=0$), keeping only the $n$ prefixes along that single path in $R_n^2$ gives
\begin{equation}
  \frac{P}{R_n} \le \left(\sum_{j=0}^{n-1} e^{-2S_j}\right)^{-1/2}.
  \label{eq:prefix-bound}
\end{equation}
Under expectation weighted by $h(X)P$ and summed over the $2^{n-1}=\lambda^{-(n-1)}$ shell-$n$ paths, the reversed trajectory starts with finite measure $q(x_0)|x_0|h(x_0)\,dx_0$ and evolves as a Markov chain with transition kernel
\begin{equation}
  P_h(x,dy) = \frac{p(x+1/y)\,h(y)}{\lambda |y|\,h(x)}\,dy.
  \label{eq:Ph-kernel}
\end{equation}
By \eqref{eq:L-def}, the unique invariant probability measure of $P_h$ is proportional to $h(x)h(1/x)\,dx/|x|$, which is integrable (as $h(x)\asymp(1+x^2)^{-1/2}$) and \emph{invariant under reciprocation} $x\mapsto 1/x$. Hence the additive step $\log|x|$ has finite absolute mean and \emph{exact mean zero}. From every $x\in\R$, $P_h$ enters a fixed compact interval with uniformly positive probability in one step, where it dominates a fixed positive multiple of $\mathrm{Unif}[2,3]$. Splitting the trajectory at these fresh minorization draws decomposes $S_n$ into nondegenerate, integrable, centered i.i.d.\ cycle sums after the first regeneration, with geometrically decaying cycle-length tails. By the classical oscillation theorem for centered i.i.d.\ random walks, $\liminf_{n\to\infty} S_n=-\infty$ almost surely, so the right-hand side of \eqref{eq:prefix-bound} tends to $0$ almost surely and $\E[h(X)(R_n-R_{n-1})]\to 0$ by bounded convergence.

Monotonicity of $L$ and $L\ge -1$ in \eqref{eq:crit-id} therefore give
\begin{equation}
  \E\bigl[h(X)|X|\,L(R_{\infty,1}(0),R_{\infty,2}(0))\bigr] = 0.
  \label{eq:crit-L-zero}
\end{equation}
At every nearby strictly localized energy $e\neq 0$, the corresponding exact identity gives $\E[h_e(X)|X|\,L(R_{\infty,1}(e),R_{\infty,2}(e))]=(2\lambda(e)-1)\E[h_e(X)R_\infty(e)]\le 0$. Retaining the full stationary tree of marks $(X,R_\infty(e))$ along any subsequential limit $(X,\widetilde{R})$ as $e\to 0$ (tight by \eqref{eq:unif-tail}), we have $\widetilde{R}\ge R_\infty(0)$ almost surely by finite-generation convergence, yet Fatou's lemma and uniform boundedness of $h(X)|X|$ yield
\begin{equation}
  \E\bigl[h(X)|X|\,L(\widetilde{R}_1,\widetilde{R}_2)\bigr] \le 0.
  \label{eq:fatou-L}
\end{equation}
Comparing \eqref{eq:crit-L-zero} and \eqref{eq:fatou-L}, strict monotonicity of $L$ in both coordinates forces $\widetilde{R}=R_\infty(0)$ almost surely. Simultaneous convergence of finite-ball entries and total $\ell^2$ norms implies spatial $\ell^2$ convergence on all three independent branches of the deleted root, proving that the normalized Palm integral \eqref{eq:palm} converges as $\epsilon\downarrow 0$ to the unique critical law $\Pi_{W_c}$ in Theorem~\ref{thm:critical}.

\section{Discussion}
\label{sec:discussion}

Theorems~\ref{thm:threshold}--\ref{thm:critical} establish a sharp single-transition picture for band-center individual eigenstate participation on random cubic graphs with box disorder. Below the unique real-operator threshold $W_c\in(16.5,30)$ (with prior numerical locator $W_c\simeq 18.17$~\cite{TM2019}), individual eigenstates are asymptotically ergodic in the strong sense $NP_2=O_p(1)$, leaving no intermediate disorder window for a nonergodic extended phase and excluding even logarithmic growth of $NP_2$ in probability. Above $W_c$—and also at $W=W_c$ in the double limit $N\to\infty$ before $\epsilon\downarrow 0$—individual eigenstates are localized with an explicit three-branch limiting IPR distribution $\Pi_W$.

The bounds allow the tightness scale to depend on $W$. Thus the large crossover volumes observed in finite-size studies~\cite{TMS2016,BiroliTarzia2018,VAKS2024} can coexist with $NP_2=O_p(1)$ at every fixed subcritical width.

Three further questions concern (i) establishing Gaussian orthogonal ensemble local eigenvalue statistics and Gaussian eigenvector fluctuations throughout the entire extended interval $(0,W_c)$, extending Ref.~\cite{OpenAI2026} beyond weak disorder; (ii) analyzing the critical scaling window when $W=W_c$ and the energy window shrinks at the level-spacing scale $\epsilon=O(1/N)$ simultaneously with $N\to\infty$; and (iii) extending the fixed-degree box-disorder methods developed here to general degree $d\ge 3$, nonzero band energies away from $e=0$, and broader disorder distributions.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing high-performance AI infrastructure services. The \href{https://zenodo.org/records/25825273/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25825273}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations and to the numerical experiments. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\end{document}